\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\newcommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\definecolor{nav}{RGB}{19,75,91}
\hypersetup{colorlinks=true,urlcolor=nav,linkcolor=black,citecolor=nav,pdfauthor={Jiarui Zhang},pdftitle={A positive torsion class with square representatives for every multiple beyond one}}
\begin{document}
\begin{center}
{\small\sffamily\color{nav} PREPRINT\qquad JANUARY 2027\par}
\vspace{10pt}
{\LARGE\bfseries\color{nav} A positive torsion class with square representatives\\[3pt]for every multiple beyond one\par}
\vspace{8pt}
{\large \href{https://orcid.org/0009-0007-3220-6520}{Jiarui Zhang}\par}
\end{center}
\begin{abstract}
We construct a crossed product of a division ring by a free abelian group of rank four and a positive atom in the Grothendieck group of its torsion category. The atom has no representative given by a full square presentation, although each multiple from two onwards does. A localization test reduces the obstruction to the nonexistence of an invariant projective lattice. For the second and third multiples we change the lattice and extension data and give an explicit correction for the two simultaneous constraints. The distinction occurs before passing to Newton polytopes.
\end{abstract}
\section*{1.\enspace Three different realization problems}\label{three-different-realization-problems}

Let \(E\) be a division ring, \(H\cong\mathbb{Z}^n\) and \(S=E*H\) a crossed product. The coefficients can be acted on nontrivially. We allow a twisting cocycle and choose a unit in each homogeneous degree. Write \(D\) for the Ore division ring. The ring \(S\) is a two-sided Noetherian domain by iterated skew Laurent extension. Let \(\mathcal T_S\) be the abelian category of finitely generated left \(S\)-modules \(M\) with \(D\otimes_S M=0\). In \(K_0(\mathcal T_S)\), defined using short exact sequences, distinguish the following nested monoids.

\begin{itemize}
\tightlist
\item
  A \textbf{positive} class is the class of an actual object. We include zero.
\item
  A \textbf{square} class has a representative which is the cokernel of a square matrix over \(S\) invertible over \(D\).
\item
  A \textbf{scalar} class is \([S/Sf]\) for \(0\ne f\in S\). This specifies a principal relation, not merely cyclic generation.
\end{itemize}

Square classes are closed under addition by block sum. Scalar classes are closed under addition by the exact sequence with maps given by right multiplication by \(g\) and projection.

\[
0\longrightarrow S/Sf\longrightarrow S/Sfg
                \longrightarrow S/Sg\longrightarrow0 .
\tag{1}
\]

We assume throughout that the rank is positive.

\par\medskip\noindent\textbf{Theorem A.} The positive monoid is free commutative. Given any finite list of modules, equality and order on their classes can be tested by one common generic localization to a skew Laurent ring in one variable.

\par\medskip\noindent\textbf{Theorem B.} There is a rank-four example with a positive atom \(c\) such that
\[
\{k\in\mathbb Z_{\ge0}:kc\text{ is square}\}
                             =\{0,2,3,4,\ldots\}.               \tag{2}
\]

The coefficient field is \(\mathbb Q(y)\), with a nontrivial action.
A rank-five version has central coefficients in \(\mathbb Q\).
Our purpose is to show failure of saturation, without asserting a
general classification by rank.

In (2) the quantifier over representatives is important. Taking direct sums of a specific module of projective dimension two does not decrease its projective dimension. Our construction instead changes its lattice and the extension data, preserving its class. The obstruction in the other direction rules out \emph{all} representatives of projective dimension at most one.

\textbf{Relation to the Newton problem.} The homomorphism of Jaikin-Zapirain, Kudlinska and Sánchez-Peralta {[}JKS, \S{}4.2{]} sends a scalar class to the convex hull of its support modulo translation. Kielak {[}K, Theorem 3.14{]} proved single-polytope representability for full square matrices. Chen {[}C2, Theorem 4.7{]} proved it for all torsion modules, answering {[}JKS, Problem 3{]} and the comparison raised in {[}C1, Remark 4.3{]}. Every integral polytope is the Newton polytope of a scalar, by taking a sum of monomials at its vertices. Our results concern the stronger problem before application of the homomorphism.  A different realization problem, for reflected sums in the group of
virtual polytopes, is treated by Blanchi [B]. The distinction in (2)
concerns the original module class.

\section*{2.\enspace A generic localization and the positive monoid}\label{a-generic-localization-and-the-positive-monoid}

For any primitive \(\phi:H\to\mathbb{Z}\), put \(R=E*\ker\phi\). With a homogeneous unit \(t\) of degree mapping to one we have \(S=R[t^{\pm1};\alpha]\). If \(M\) is an \(S\)-module then

\[
0\longrightarrow S\otimes_R M
     \xrightarrow{\theta-1} S\otimes_R M
     \xrightarrow{\mathrm{mult}}M\longrightarrow0,\qquad
          \theta(s\otimes v)=st\otimes t^{-1}v .
\tag{3}
\]

Here and below finite over a ring means finitely generated. The map is well defined by \(rt=t\alpha^{-1}(r)\). The additive coordinates \(t^j\otimes t^{-j}v_j\) make \(\theta\) the bilateral shift on finite-support sequences and multiplication the sum map. If \(M\) is finite and torsion over \(R\), both induced modules are objects of \(\mathcal T_S\), so \([M]=0\). This cancellation is {[}O, Lemma 7.10{]}.

Call \(\phi\) \textbf{admissible} for \(M\in\mathcal T_S\) if \(M\) is finitely generated over \(R\). Such characters exist simultaneously for any finite list when \(n>0\). Choose a nonzero left annihilator of each of finitely many generators for each module, using Ore localization. Choose \(\phi\) to separate all distinct exponents within each annihilator, avoiding finitely many proper rational hyperplanes. Both extreme coefficients of the annihilator as a Laurent polynomial in \(t\) are then units over \(R\). Its relation on a generator and all translates by powers of \(t\) express all translates of that generator in a fixed finite block over \(R\). This proves admissibility. It passes to all subquotients by Noetherianity.

Put \(K=\mathrm{Ore}(R)\), \(T=K[t^{\pm1};\alpha]\), \(M_\phi=T\otimes_S M\). The ring \(T\) sits in \(D\) by clearing common left denominators, and \(T\cong K\otimes_R S\) as a right \(S\)-module, so localization is exact. Each localized torsion module is finite dimensional over \(K\) by the same recurrence applied now over the division ring. Write \(\lambda_\phi(M)\) for the Jordan--Hölder multiplicities over \(T\).

\textbf{Order test.} If \(\phi\) is admissible for \(M,N\), then

\[
\begin{split}
 [M]=[N]&\ \Longleftrightarrow\ \lambda_\phi(M)=\lambda_\phi(N),\\
 [M]-[N]\ \text{is positive}
     &\ \Longleftrightarrow\ \lambda_\phi(M)\ge\lambda_\phi(N)
                        \quad\text{coordinatewise}.
 \end{split}                                                     \tag{4}
\]

In the second line the difference can be represented by a finite direct sum of subquotients of \(M\). The positive monoid in \(K_0(\mathcal T_S)\) is free commutative. The group is free abelian on the same generators.

\par\smallskip\noindent\textit{Proof.} Necessity follows by exact localization and Jordan--Hölder. For sufficiency first remove the \(R\)-torsion kernels of the maps into the localizations. They are \(R\)-finite by admissibility and have class zero by (3). Thus \(M\) and \(N\) can be viewed as \(S\)-stable \(R\)-finite lattices in their localizations. Two such lattices with isomorphic localizations have the same class. Identify the localizations, take the sum of the two lattices, and use (3) on the quotient by either. Indeed each quotient is \(R\)-finite and \(R\)-torsion. No claim that these lattices are isomorphic is needed.

Intersect a composition series of \(M_\phi\) with its lattice. The resulting filtration localizes to the given series: an element of any term of the series is brought into the lattice by a nonzero left denominator from \(R\), without leaving that term. Every successive quotient is a lattice in the corresponding simple quotient. The comparison just proved identifies the classes of matching factors arising from \(M\) and \(N\). The remaining factors yield (4).

To prove freeness, call a nonzero positive class an atom if it is not the sum of two nonzero positive classes. If \(U\) is \(\phi\)-admissible and \(U_\phi\) is simple, the same is true of \(U_\psi\) for \textbf{any} admissible \(\psi\). Indeed a composition series for the latter lifts to subquotients of \(U\) of nonzero class. Each such subquotient is still \(\phi\)-admissible and has nonzero \(\phi\)-localization by (4), which precludes two or more factors. The localization also cannot be zero by (4). To rule out an abstract positive decomposition \([U]=[V]+[W]\), choose a character simultaneously admissible for all three and use finite length. One of the classes must vanish. Thus the lifted factors are atoms. Conversely every atom occurs in this way, by decomposing a representative. For any equality of two finite sums of atoms choose a common admissible character for all representatives. Each localizes to a simple object, and (4) identifies precisely the equal classes. Uniqueness follows. The group is generated by its positive monoid. The rank-zero case has zero group. \(\square\)

Taking a common admissible character is essential here. A fixed direction can annihilate nonzero classes. The test is a mathematical reduction to composition factors. It assumes no decision procedure for isomorphism of simple modules over arbitrary skew fields.

\section*{3.\enspace A projective lattice criterion}\label{a-projective-lattice-criterion}

Fix an admissible \(\phi\) for \(M\). The following three conditions are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The class \([M]\) is square.
\item
  Some \(N\) of class \([M]\) has \(\mathrm{pd}_S N\le1\).
\item
  There is a finite-dimensional left \(K\)-space with a bijective \(\alpha\)-semilinear map, having the same composition factors as \(M_\phi\) over \(T\), and containing a finitely generated projective left \(R\)-lattice preserved bijectively by that map.
\end{enumerate}

A lattice is a submodule spanning the ambient vector space over \(K\). Condition 3 leaves the extension data free. In fact \textbf{every} representative in condition 2 is finite projective over \(R\). We prove this point because a general representative of a class finite over a chosen kernel ring need not be finite over it.

\subsection*{3.1.\enspace The relative dual}\label{the-relative-dual}

For a left \(S\)-module \(U\) finite over \(R\), (3) gives natural right \(R\)-module isomorphisms

\[
\mathrm{Ext}^{i+1}_S(U,S)
              \cong \mathrm{Ext}^i_R(U,R),\qquad i\ge0.    \tag{5}
\]

Indeed, induce a resolution by finite free \(R\)-modules to resolve \(S\otimes_R U\) over \(S\), graded in powers of \(t\) with generators in degree zero. The \(i\)-th Ext group of this induced module against \(S\) decomposes as the direct sum over \(j\in\mathbb{Z}\) of \(\mathrm{Ext}^i_R(U,Rt^j)\), since the free terms are finite. Precomposition with \(\theta\) has degree \(+1\). Lift it on the induced resolution, lifting successive basis vectors homogeneously by exactness. Its inverse gives inverse isomorphisms on the summands. Thus \(\theta^*-1\) has zero kernel and cokernel isomorphic as a right \(R\)-module to the degree-zero summand, by transporting each coordinate back to zero. The long exact sequence gives (5). The same proof works for right modules.

For any \(U\in\mathcal T_S\) set \(U^\#=\mathrm{Ext}^1_S(U,S)\). If \(U\) is \(R\)-finite then \(U^\#\) is right \(R\)-finite by (5), using a finite presentation and right Noetherianity. If its class is zero then \(U^\#=0\): choose any admissible kernel ring for it, use (4) to see that \(U\) is torsion over that ring and apply (5). A finite sum of positive classes is zero only when each class is zero by Theorem A.

\subsection*{3.2.\enspace Comparing representatives}\label{comparing-representatives}

Now let \([N]=[M]\). Choose composition series of \(M_\phi,N_\phi\) and identify their factors up to permutation by Jordan--Hölder, since localization is exact. Pull both filtrations back to \(M,N\), respectively, retaining the kernels of localization as bottom pieces. The resulting pieces for \(M\) consist of an \(R\)-torsion \(R\)-finite module of class zero and \(R\)-finite spanning lattices \(M_i\) inside simple factors \(V_i\). For \(N\) the pieces are the localization kernel \(D_1\) and spanning \(S\)-submodules \(L_i\subset V_i\). The intersections \(F_i=L_i\cap M_i\) span \(V_i\) by clearing left denominators. Since \(M_i/F_i\) is \(R\)-finite and \(R\)-torsion, its class is zero. We conclude

\[
[N]-[M]=[D_1]+\sum_i [L_i/F_i] =0.
\]

Consequently \(D_1^\#=(L_i/F_i)^\#=0\). The long exact sequences give injections \(L_i^\#\hookrightarrow F_i^\#\). The targets are finite over \(R\) since \(F_i\subset M_i\) is. The long exact sequences of the pulled-back filtration of \(N\) therefore show \(N^\#\) right \(R\)-finite by induction, including when \(M_\phi=0\).

Suppose in addition \(\mathrm{pd}_S N\le1\). Dualizing a finite projective resolution \(0\to P_1\to P_0\to N\to0\) gives

\[
0\to P_0^*\to P_1^*\to N^\#\to0,
\]

since \(\mathrm{Hom}_S(N,S)=0\). Dualizing once more and using biduality of the projectives gives \(N^{\#\#}\cong N\). Apply the right-module version of the relative dual calculation to \(N^\#\) to conclude that \(N\) is left \(R\)-finite. Restriction gives \(\mathrm{pd}_R N\le1\), and the relative shift yields \(\mathrm{Ext}^1_R(N,R)=\mathrm{Ext}^2_S(N,S)=0\). Taking a finite free presentation, the kernel is finite projective, so the extension splits and \(N\) is projective over \(R\).

This proves (2) implies (3). Clearly (1) implies (2). For (3) take the stated lattice \(P\). It lies in \(\mathcal T_S\) by finite-dimensionality over \(K\) after localization. Comparing the pulled-back filtrations for \(P\) and \(M\) as above shows \([P]=[M]\) because now \emph{all} corresponding quotients by the intersections are \(R\)-finite and \(R\)-torsion. The relative exact sequence for \(P\) has the same finite projective \(S\)-module \(S\otimes_R P\) in both places. Add the identity on a common projective complement to obtain the required full square presentation. This proves (1).

\section*{4.\enspace A positive atom without any square representative}\label{a-positive-atom-without-any-square-representative}

We now prove the nonrepresentability assertion in Theorem B. In rank four use the data

\[
\begin{split}
 E&=\mathbb{Q}(y),\quad R=E[x_1^{\pm1},x_2^{\pm1},x_3^{\pm1}],\\
 \sigma(y)&=3y,\quad\sigma(x_i)=x_i,\quad
 S=R[t^{\pm1};\sigma],\quad K=\mathrm{Frac}R.
 \end{split}                                                     \tag{6}
\]

The rank-five example takes \(E=\mathbb{Q}\) and \(R=\mathbb{Q}[y^{\pm1},x_1^{\pm1},x_2^{\pm1},x_3^{\pm1}]\) with the same action. In that case \(E\) is central and \(ty=3yt\) is the only nontrivial commutation rule among the Laurent generators. In both cases \(\phi\) denotes \(t\)-degree. Write \(u_i=x_i-1\) and \(u=(u_1,u_2,u_3)^\top\). Our underlying \(R\)-module and the ambient vector space are

\[
M=R^3/Ru,\qquad V=K^3/Ku .                        \tag{7}
\]

The map \([v]\mapsto u\times v\) identifies \(M\) with \(\ker u^\top\) by the Koszul complex of the regular sequence \(u_1,u_2,u_3\). Thus \(M\) embeds in \(V\) and equals the intersection of its localizations at height-one primes there: apply the intersection property of the Laurent unique factorization domain to the displayed kernel. It is not projective. A splitting of the presentation in (7) would require the three \(u_i\) to generate the unit ideal.

For cyclic triples \((i,j,k)\) define

\[
\ell_i=u_j e_k-u_k e_j,\quad N_i=e_i\ell_i^\top,\quad
 B_i=I+y^iN_i,\quad A=B_1B_2B_3,\quad t v=A\sigma(v).
 \tag{8}
\]

All \(N_i\) have square zero and annihilate \(u\). Thus \(A\) has determinant one and fixes \(u\). The semilinear action descends to \(M\) and \(V\). In particular \(M\) is \(S\)-torsion by linear dependence of translates over \(K\) followed by clearing left denominators.

\subsection*{4.1.\enspace Simplicity at the generic point and all periodic divisors}\label{simplicity-at-the-generic-point-and-all-periodic-divisors}

Every height-one prime with a finite orbit is fixed and has an irreducible generator over \(\mathbb{Q}\) in the \(x\) variables. In rank four normalize a Laurent generator by translating its lexicographically least exponent to zero and making that coefficient one. Every other coefficient must be fixed by a positive power of \(y\mapsto3y\), hence rational constant, as seen from its Laurent series at zero. In rank five normalize in all four commuting variables. The ratio of coefficients of two different \(y\)-degrees could not be periodic.

Both the generic field \(K\) and the residue fields of the fixed height-one primes are therefore \(k(y)\) for fields \(k\) fixed by \(\sigma\). In these fields at most one \(u_i\) vanishes since no irreducible factor divides two distinct parameters. The quotient by \(u\) has dimension two with basis over \(k\) before adjoining \(y\). Its descended matrix \(A(y)\) belongs to \(SL_2(k[y])\). We claim that in all these fields \(A\sigma\) has no invariant line.

Suppose first its leading matrix coefficient \(A_m\) has nonzero trace and \(m=\deg A>0\). If an invariant line exists, take a polynomial vector \(v(y)\) spanning it with entries coprime in \(k[y]\). Then

\[
A(y)v(3y)=c v(y),\qquad c\in k^\times ,
\]

because both vectors are primitive over \(k[y]\) and proportional over \(k(y)\). If \(v_n\ne0\) is its leading coefficient, comparison in degree \(m+n\) gives \(A_m v_n=0\). Rewriting the same equation with \(A^{-1}=\mathrm{adj}A\) gives \((\mathrm{adj}A_m)v_n=0\), since the adjugate for two by two matrices is linear in the entries. Adding yields \((\mathrm{tr} A_m)v_n=0\), a contradiction.

When \(u_1u_2u_3\ne0\), the leading term is \(y^6N_1N_2N_3\). Its trace on the quotient equals the trace on the original space, since the product kills \(u\). This trace is \(-u_1u_2u_3\ne0\). When \(u_k=0\), let \(i,j\) be the other two indices. On the quotient the images of \(e_i,e_j\) are nonzero and proportional. The two operators \(N_i,N_j\) are nonzero multiples of a common rank-one nilpotent, and have both products zero. They map \(e_k\) to nonzero multiples of the common line. The operator \(N_k\) maps this line nontrivially to \(k e_k\) and kills \(e_k\). If necessary replace \(B_1B_2B_3\) by \(B_2B_3\sigma(B_1)\), the semilinear change of basis by \(B_1\); this puts the two proportional factors next to each other. Their product is the identity plus a polynomial multiple of their common nilpotent, of degree exactly \(\max(i,j)\) since the powers are distinct. Multiplication by the remaining factor now has leading term of degree \(k+\max(i,j)\) with nonzero trace, from the product of the two opposite shears. Thus the leading coefficient test applies in this case too. This proves the claimed simplicity.

\subsection*{4.2.\enspace The lattice obstruction}\label{the-lattice-obstruction}

By Theorem A the class \(c=[M]\) is an atom. If some module of class \(c\) had projective dimension at most one, the criterion in Section 3 and simplicity would give an \(R\)-finite projective lattice \(L\subset V\) preserved in both directions. Two finite spanning lattices \(L\) and \(M\) agree at all but finitely many height-one primes by clearing denominators both ways. Their discrepancy set is \(\sigma\)-invariant, hence consists of fixed primes \((f)\). In each such discrete valuation ring multiply \(L_{(f)}\) by the power of \(f\) putting it inside \(M_{(f)}\) but not inside \(fM_{(f)}\). This is allowed because \(\sigma(f)=f\). Its nonzero image in \(M_{(f)}/fM_{(f)}\) is invariant in both directions and hence full by Section 4.1. Nakayama\textquotesingle s lemma gives equality. Combine the finitely many rescalings into one scalar \(b\in K^\times\). The projective lattice \(L\) also equals the intersection of its height-one localizations, by the assertion for free modules and passage to a direct summand. Hence \(bL=M\). This contradicts nonprojectivity over \(R\).

Thus even equality of the torsion class with that of a full square cokernel is impossible. Extra central Laurent variables can be added to either example. Localizing them first gives the same contradiction over a purely transcendental extension of the constant field.

\section*{5.\enspace Every multiple from two on is square}\label{every-multiple-from-two-on-is-square}

Keep (6)--(8) and set \(\mathcal{I}=(u_1,u_2,u_3)\). We construct representatives of \(2c\) and \(3c\). Take \(a=1\) or \(2\) and reuse the letter \(V\) locally for \((R^3)^a\). Denote by \(u^{(i)}\) the column \(u\) in block \(i\) and zero elsewhere. Write \(\mathcal{A}\) for the block sum of \(a\) copies of \(A\) and put

\[
P(w)=\sum_{i=1}^{a} e_i^\top w_i,\qquad w\in V.
\]

This is a fixed split linear functional with rational coefficients. Here and below in this section the letter \(D\) denotes a constraint module, not the division ring. Define

\[
D=\{(v,w)\in R^3\oplus V\mid u^\top v=P(w)\}.
\]

It is free of rank \(3a+2\) by eliminating a coordinate of \(w\). Projection to \(V\) has image \(V'=\{w:P(w)\in\mathcal{I}\}\) and kernel \(B_0=\ker u^\top\). The endomorphism \(t=\mathcal{A}\sigma\) preserves \(V'\) in both directions because \(A\equiv I\) modulo \(\mathcal{I}\). The action \(t=A^{-\top}\sigma\) on \(B_0\) identifies it with \(M\) by \([v]\mapsto u\times v\). This is an isomorphism by the Koszul complex, with equivariance following from \(\det A=1\) and \(Au=u\).

We will put on \(D\) the semilinear action

\[
t(v,w)=(A^{-\top}\sigma(v)+C\,\sigma(w),\
                                      \mathcal{A}\sigma(w)),
                  \tag{9}
\]

where \(C:V\to R^3\) is \(R\)-linear. For this it suffices to have

\[
u^\top C=P(\mathcal{A}-I).
                  \tag{10}
\]

Indeed \(u^\top A^{-\top}=u^\top\) and the block triangular transformation on the ambient free module is invertible, carrying the defining constraint to its image by \(\sigma\).

In addition we want fixed lifts of the columns \(u^{(i)}\):

\[
r_i=(v_i,u^{(i)}),\qquad v_i=e_i+\frac{2y^i}{3^i-1}\ell_i,\qquad
             C u^{(i)}=v_i-A^{-\top}\sigma(v_i).
                  \tag{11}
\]

One has \(u^\top v_i=u_i=P(u^{(i)})\), so \(r_i\in D\). The coefficient in \(v_i\) is essential. For constant \(v_i=e_i\), the two conditions impose opposite first-order signs.

\subsection*{5.1.\enspace Solving both constraints exactly}\label{solving-both-constraints-exactly}

Write \(C=(C_1,\ldots,C_a)\) in blocks. Define the skew matrix \(J_i\) by \(J_i z=-e_i\times z\). Then \(J_i u=-\ell_i\) and \(u^\top J_i=\ell_i^\top\). Modulo \(\mathcal{I}^2\) we have

\[
A=I+\sum_j y^j e_j\ell_j^\top,\qquad
        A^{-\top}=I-\sum_j y^j\ell_j e_j^\top.
\]

Thus the row \(e_i^\top(A-I)\) equals \(u^\top y^i J_i\) up to an element of \(\mathcal{I}^2\) in each entry. Every element of \(\mathcal{I}^2\) is a sum of the \(u_j\) times elements of \(\mathcal{I}\). Choose \(C_i^0\equiv y^i J_i\) modulo \(\mathcal{I}\) with \(u^\top C_i^0=e_i^\top(A-I)\) exactly. Then

\[
d_i=v_i-A^{-\top}\sigma(v_i)-C_i^0 u
                \in B_0\cap\mathcal{I}^2 R^3.                    \tag{12}
\]

Indeed the \(u\)-pairing is zero by \(Au=u\), while the coefficient of \(\ell_i\) at first order in the displayed difference is

\[
\frac{2 y^i}{3^i-1}(1-3^i)+y^i+y^i=0 .
\]

Now \(B_0\cap\mathcal{I}^2 R^3=\mathcal{I} B_0\). For detail, \(B_0\) is generated by the three Koszul columns \(\ell_j\). Their linear parts are independent over \(R/\mathcal{I}\) in \((\mathcal{I}/\mathcal{I}^2)^3\), by comparing the coefficients of the independent parameters. Any combination in \(\mathcal{I}^2 R^3\) therefore uses coefficients in \(\mathcal{I}\). Write \(d_i=\sum_j u_j k_{ij}\) with \(k_{ij}\in B_0\). Adding to \(C_i^0\) the matrix with these three columns gives \(C_i\). This addition does not change \(u^\top C_i^0\) and changes \(C_i^0 u\) by exactly \(d_i\). Conditions (10)--(11) follow.

\paragraph{Explicit correction.}
For an alternative formula set \(C_i^0=y^iJ_i B_{i+1}\cdots B_3\).
Then \(u^\top C_i^0=e_i^\top(A-I)\) and \(C_i^0u=-y^i\ell_i\).
Write \(h_i=2y^i/(3^i-1)\). Start with \(H_3=-3^ih_iJ_i\).
For \(j=3,2,1\), in this order, set
\[
 w_j=e_i+H_j u,\qquad
 H_{j-1}=H_j+y^j(e_j^\top w_j)J_j.
\]
Here \(w_3=\sigma(v_i)\), and \(e_i+H_{j-1}u=B_j^{-\top}w_j\),
so \(e_i+H_0u=A^{-\top}\sigma(v_i)\). Put
\[
 C_i=C_i^0+\sum_{j=1}^3 y^j\ell_j e_j^\top H_j.
\]
Here each \(H_j\) and \(w_j\) is computed separately for the chosen block \(i\).
The correction has zero left pairing with \(u\). Applied to \(u\) it
gives \(\sum_j y^j\ell_j e_j^\top(w_j-e_i)\), which is exactly
\(v_i-A^{-\top}\sigma(v_i)-C_i^0u\) by telescoping and
\((1-3^i)h_i+2y^i=0\). This verifies both constraints with no choice of lifts.

\subsection*{5.2.\enspace The quotient and its class}\label{the-quotient-and-its-class}

Let \(U=\bigoplus_i R r_i\). The quotient \(N_a=D/U\) is free over \(R\). Write \(h_i=2y^i/(3^i-1)\) and make the invertible triangular change of variables

\[
v'=v-\sum_i h_i(e_i\times w_i),\qquad
                  w'_i=w_i-(v')_i u.
\]

It sends \(r_i\) to \((e_i,0)\) and changes the equation for \(D\) to

\[
\sum_{j>a}u_j(v')_j=
                \sum_{i\le a}(e_i^\top+h_i\ell_i^\top)w'_i .
\]

Indeed \(u\cdot(e_i\times w_i)=-\ell_i^\top w_i\). The coefficient of the first component of \(w'_1\) is one. Eliminate that component and quotient out \((v')_1,\ldots,(v')_a\). This gives a free module of rank \(2a+2\).

The \(r_i\) are fixed under the semilinear action, so \(N_a\) is an \(S\)-module. Projection to \(V\) gives the exact sequence

\[
0\longrightarrow M\longrightarrow N_a
            \longrightarrow V'/\sum_i R u^{(i)}
            \longrightarrow0 .
\]

The last term embeds into \(M^a\) with quotient \(V/V'\cong R/\mathcal{I}\) as an \(R\)-module. This quotient is finite and torsion over \(R\), so its class in the torsion category of \(S\) vanishes by induced-module cancellation. All the displayed modules finite over \(R\) are torsion over \(S\) by linear dependence of translates over the quotient field of \(R\). Hence \([N_a]=(a+1)c\).

Finally the relative sequence

\[
0\to S\otimes_R N_a\xrightarrow{\theta-1}
         S\otimes_R N_a\to N_a\to0,\qquad
       \theta(s\otimes n)=st\otimes t^{-1}n
\]

has identical free terms of rank \(2a+2\). This gives a square presentation which becomes invertible over the Ore division ring. Direct sums of the cases \(a=1,2\) give all \(n\ge2\). The proof constructs a representative of the \textbf{class} \(nc\). It does not assert that the specific direct sum \(M^n\) has projective dimension one. In fact its underlying \(R\)-module remains nonprojective.

\section*{Verification and provenance}
\begingroup\small
The file \texttt{Square.lean} verifies the two leading kernel equations imply zero when the leading trace is nonzero. It also checks the scalar cancellation, inverse coordinate changes and the additive passage from two and three to all higher multiples. The file \texttt{Correction.lean} proves the two simultaneous identities from the linear factorizations and first-order cancellation in Section 5.1. The script \texttt{verify.py} uses SymPy 1.14.0 to verify polynomial identities for the shears, the four leading cases, the corrected lifts and the quotient coordinates for both block counts. These checks do not establish the categorical comparison, the divisor argument or the full obstruction.

This article revises part of an \href{https://github.com/jiaruiz077-cloud/F06-math-/blob/78ab87910082445a53561f04e1994b3eb7c31522/20-Positive-Torsion-Classes-and-the-Limits-of-Square-Presentations.pdf}{earlier public preprint}. Generative AI contributed substantially to the mathematical arguments and writing. OpenAI Codex assisted with literature comparisons, revision, Lean proofs and finite checks. An earlier Gemini-assisted review informed the verification scope. The attached Lean proofs were written separately. No external peer review is claimed.\par\endgroup

\end{document}